\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.05in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Bipartite Perfect Matching Requires Exponentially Large Monotone Span Programs over Every Field},
  pdfauthor={Qian Peng and Peiwei Wu}
}

\newtheorem*{mainthm}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\newcommand{\F}{\mathbb{F}}
\newcommand{\HH}{\mathcal{H}}
\newcommand{\ZZ}{\mathcal{Z}}
\newcommand{\DD}{\mathcal{D}}
\newcommand{\LL}{\mathcal{L}}
\newcommand{\NN}{\mathcal{N}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\eps}{\varepsilon}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\rows}{row}
\DeclareMathOperator{\Inj}{Inj}
\title{Bipartite Perfect Matching Requires Exponentially Large Monotone Span Programs over Every Field}
\author{Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.} \and Peiwei Wu}
\date{January 1, 2027}

\begin{document}
\maketitle

\begin{abstract}
For every field \(\mathbb F\) and every \(n\ge 1\), the minimum monotone
span program size for bipartite perfect matching on \(K_{n,n}\) satisfies
\(2^{n/867 - 15}\le s_{\mathbb F}(n)\le n^2 4^n\), and every perfect
linear secret-sharing scheme for this access structure requires at least
\(\ell\,2^{n/867 - 15}\) share symbols for an \(\ell\)-symbol secret.
Each edge is a participant, and the field may vary with \(n\).
We construct a matrix whose rows correspond to perfect matchings and
whose columns describe rectangles of missing edges that preclude a
perfect matching. Every perfect matching meets every such rectangle.
For each edge, the submatrix on matchings and rectangles containing
that edge has exponentially smaller rank. Two ports on each shore encode five
records in an ordinary block. An empty record yields four independent
differences of point masses in every characteristic. A pigeonhole
problem links a small set of blocks. On the support of a row, each
intersection reveals a collision among at most three pigeons.
A linear normal form ordered by monomial support size gives weights
of total mass one that cancel on these collisions even when several
other records are fixed. Counting the surviving tensor
components gives the rank bound.
\end{abstract}

\section{Introduction}

On four vertices per shore, suppose the first three vertices on the
left have neighbors only among the first two on the right. The identity
matching violates this restriction at just one edge, \((3,3)\).
Swapping the images of \(2\) and \(4\) gives two violations, at
\((2,4)\) and \((3,3)\). In either case an edge in the rectangle
\(\{1,2,3\}\times\{3,4\}\) certifies the disagreement between the
matching and the proposed restriction. How much information about all
such disagreements can one edge carry?

For a linear test of perfect matching, rank gives a precise way to ask
this question. Each row pairs a perfect matching with a function of the
forbidden rectangle. We want many independent functions, yet very few
independent restrictions when a particular edge belongs to both the
matching and the rectangle. The simplest source of independence is a pair of
rectangles that a matching treats identically within one block. The
difference of their point masses has sum zero, even in characteristic
two. A product of such differences can hide almost all the blocks from
an edge. The difficulty is that some edge must still meet the rectangle.

\subsection{The model and the bound}

The shores \(L\) and \(R\) have \(n\) vertices each, and a graph is a
subset of \(E=L\times R\). A \emph{monotone span program} over a field
\(\F\) consists of a target \(\tau\) and rows \(v_1,\ldots,v_s\) in a
common vector space over \(\F\). Row \(j\) has one label \(e_j\in E\).
On input \(G\subseteq E\) the program accepts precisely when
\[
       \tau\in\operatorname{span}_{\F}\{v_j:e_j\in G\}.
\]
Labels may repeat. The size is the number of rows, with no restriction
on ambient dimension. Monotonicity refers to the availability of rows.
All entries and all coefficients in a representation of the target
may be arbitrary field elements. We write \(s_{\F}(n)\) for the minimum
size of a program accepting exactly the graphs with a perfect matching.

The same predicate defines an access structure. There is one participant
per edge, and a coalition qualifies if its edges contain a perfect
matching. A secret consists of \(\ell\) field symbols. The length of
a share is its number of field symbols, and lengths may differ among
participants. Section~\ref{sec:sharing} gives the algebraic reconstruction
and privacy conditions, including their interpretation over infinite
fields.

\begin{mainthm}
For every field \(\mathbb F\) and every integer \(n\ge 1\),
\begin{equation}\label{eq:main}
          2^{n/867 - 15} \le s_{\mathbb F}(n) \le n^2 4^n .
\end{equation}
Every perfect linear secret-sharing scheme for the matching access
structure with an \(\ell\)-symbol secret, \(\ell\ge 1\), has total
share length at least \(\ell\cdot 2^{n/867 - 15}\).
\end{mainthm}

Thus \(s_{\F}(n)=2^{\Theta(n)}\) uniformly in the choice of field.
This includes \(\mathbb F_2\), every prime field \(\mathbb F_p\), all
finite extensions of these fields, \(\mathbb R\), and \(\mathbb C\).
Even a different field for each \(n\) gives the same bounds. The
parameter \(n\) counts vertices on one shore. There are \(n^2\) input
bits and as many participants.

\subsection{Where the rank is lost}

In a block with two vertices, or \emph{ports}, on each shore, a rectangle
can select left port \(1\) and omit right port \(2\). An internal matching
that sends \(1\) to \(2\) then misses the rectangle. The same matching
also misses it when the block selects no left port and omits no right
port. Comparing each of the four possible port pairs with this one
empty record gives four independent differences. Just two internal
bijections suffice to realize all four choices of a selected port
and its omitted mate.

Each of a small set of active blocks supplies a pigeon and a
hole. An extra block supplies one more pigeon. As the pigeons
choose holes, every hit on the support of a row reveals a collision.
At most three choices determine both the hit and the full record
at its destination. We give the assignments weights in the field
with total mass one, yet every collision pattern on sufficiently
few pigeons has mass zero. Summing out the active and extra blocks
recovers the independent differences. After restriction to an edge,
cancellation persists with the destination record fixed. The physical
edge fixes the destination across all active sets, so one dimension
bound covers all its restricted rows.

The existence of these weights is the algebraic issue. Even locally,
the number of injections can vanish in the field. We show that a
fixed extension of partial injections makes normal forms agree on
overlapping sets of coordinates. Evaluation of one linear operator
then gives all the weights at once. The same
operator construction works in every characteristic, although its
coefficients may depend on the field.

\subsection{Prior work and scope}

The Boolean permanent tests for a bipartite perfect matching.
Razborov proved a superpolynomial monotone circuit lower
bound~\cite{Raz85}. Alon and Boppana developed the method of
approximations further for clique~\cite{AB87}. Raz and Wigderson
proved a linear depth lower bound for bounded-fan-in monotone
circuits for matching~\cite{RW92}.

Anthropic's Note~000153~\cite{A153} uses blocks, an empty symbol
or a port pair, internal permutations and active choices on a
pigeonhole graph in its monotone circuit lower bound for matching.
Its negatives delete both directions of a cut with shore imbalance
one. The note separates this promise with one span program row
per edge. The vectors \(\mathbf e_u+\mathbf e_v\) of a perfect
matching sum to the all-ones target. The difference of the two
shore sums inside the cut vanishes on every remaining edge vector
and takes value \(\pm1\) on the target over every field.

Karchmer and Wigderson introduced span programs and related the
monotone model to linear secret sharing~\cite{KW93}. Babai, G\'al,
and Wigderson proved superpolynomial monotone span program lower bounds
and asked about matching~\cite[after Theorem~1.2]{BGW99}.
G\'al's characterization supplies the rank framework~\cite{Gal01}.
For other functions over the reals, Robere et al.~\cite{RPRC16}
proved exponential lower bounds and Pitassi and Robere~\cite{PR17}
proved strongly exponential ones. Pitassi and Robere's later lifting of
Nullstellensatz degree~\cite{PR18} gives a lower bound of
\(v^{\Omega(\log v)}\) rows for directed reachability over every field.

This implies \(n^{\Omega(\log n)}\) rows for matching. On \(v=n+1\)
vertices with distinct terminals \(s,t\), omit \(t\) from the left
copy and \(s\) from the right. Use surviving nonloop arcs as edges
from left to right and fix the internal identity edges to one.
A simple \(s\)--\(t\) path extends by unused identities. Matched
successors from \(s\) must reach \(t\), since \(s\) has no
predecessor and no vertex has two. Delete rows for constant-zero edges
and quotient by the span of rows for constant-one edges. The
projection adds no rows.

Our earlier five-port construction~\cite{PW27} gave
\(2^{n/384000-O(1)}\) over the reals.\footnote{The first version
appeared on January 1, 2027. Zenodo hosts
\href{https://doi.org/10.5281/zenodo.25874036}{the all-field preprint}
and the \href{https://doi.org/10.5281/zenodo.25872783}{record for all versions}.}
Here two ports and a fixed local extension give a rank witness
for matching over every field, with coefficient \(1/867\) in the
exponent. Khazaei gave the general amortized rank bound for vector
secrets~\cite[Theorems~1.1 and~3.1]{Kha26}.
Section~\ref{sec:sharing} proves the transfer directly for our
indexed rows.

\section{A rank inequality for matching}\label{sec:transfer}

Throughout the proof \(\F\) is an arbitrary field. All ranks are over
\(\F\), and weights add in \(\F\). Dimensions, probabilities in the
graph construction and numerical estimates have their ordinary integer
or real meanings.

A rectangle \(H=A\times B\) with \(|A|+|B|=n+1\) leaves only
\(|A|-1\) right vertices outside \(B\). Every perfect matching
\(\pi\) therefore contains an edge of \(H\). We call such an edge
a \emph{hit}. The family of \emph{Hall rectangles} is
\[
   \HH=\{A\times B:A\subseteq L,\ B\subseteq R,\ |A|+|B|=n+1\}.
\]
On the positive input \(\pi\) and the negative input \(E\setminus H\),
the hits are exactly the possible answers to the monotone
Karchmer--Wigderson relation~\cite{KW88}. The relevance of these
rectangles to arbitrary negative inputs follows from Hall's matching
criterion~\cite{Hall35}. We include the argument since we also need
the criterion on unequal shores.

\begin{lemma}\label{lem:hall}
A finite bipartite graph has a matching covering its left shore if and
only if each left set has at least as many neighbors as vertices.
On equal shores, a graph has a perfect matching if and only if its
edge set meets every member of \(\HH\).
\end{lemma}

\begin{proof}
The matched neighbors of a left set must be distinct. Conversely, if a
maximum matching misses a left vertex, the alternating search from that
vertex follows unmatched edges to the right and matched edges back to
the left. An unmatched right vertex reached by the search would give
an alternating path along which exchanging the two types of edges
increases the matching size. Thus every reached right vertex is matched.
The reached left set consists of their mates and the starting vertex.
All its neighbors were reached, including the mate of any vertex that
has one. This set has one fewer neighbor than its size.

On equal shores, a deficient left set \(A\) has at least \(n+1-|A|\)
right vertices outside its neighborhood. Any \(n+1-|A|\) of them
form a set \(B\) for which \(A\times B\) is missing. Conversely,
a missing rectangle of this size makes \(A\) deficient.
\end{proof}

Let \(M\) be any matrix over \(\F\) whose row \(i\) is associated with
a perfect matching \(\pi_i\) and whose columns are indexed by members
of \(\HH\). A matching may occur many times, and any subset of the
rectangles suffices. For \(e\in E\), the submatrix \(M_e\) consists of
the rows with \(e\in\pi_i\) and the columns with \(e\in H\). The
entries of \(M\) are otherwise unconstrained.

\begin{lemma}[Rank transfer]\label{lem:transfer}
If a monotone span program with labels \(e_1,\ldots,e_s\) computes
perfect matching, then
\begin{equation}\label{eq:transfer}
      \rank M\le \sum_{j=1}^s\rank M_{e_j}
                    \le s\max_{e\in E}\rank M_e .
\end{equation}
\end{lemma}

\begin{proof}
Acceptance of \(\pi_i\) gives a representation
\[
     \tau=\sum_{j=1}^s a_{ij}v_j,\qquad
     a_{ij}=0\quad\text{if }e_j\notin\pi_i .
\]
At \(E\setminus H\) the available span excludes \(\tau\). A basis of
that span extends first by \(\tau\) and then to a basis of the ambient
space. The dual functional at \(\tau\) in this basis vanishes on the
available span. Its values \(b_{jH}\) on the rows satisfy
\[
     \sum_{j=1}^s a_{ij}b_{jH}=1,\qquad
     b_{jH}=0\quad\text{if }e_j\notin H .
\]
Multiplying \(M_{iH}\) by the first identity gives
\[
     M=\sum_{j=1}^s
        \diag\bigl((a_{ij})_i\bigr)\,M\,\diag\bigl((b_{jH})_H\bigr).
\]
The \(j\)th summand rescales rows and columns of \(M_{e_j}\) and
inserts zeros outside them. Rank subadditivity gives
\eqref{eq:transfer}.
\end{proof}

Our task is now to make the rank of \(M\) large relative to every
\(\rank M_e\). We shall view a row as a function of \(H\). For a row
with \(e\in\pi_i\), restriction to columns containing \(e\) followed by
extension by zero is multiplication by \(\chi_e(H)=\ind_{\{e\in H\}}\).
This description lets us compare all the restricted rows in a common
space of functions.

\section{A graph for extending local choices}\label{sec:graph}

The functions we need will arise from assignments of pigeons to holes.
One more pigeon than holes guarantees a collision. Locally we want a
stronger property than the mere existence of assignments without
collisions. A single choice for some new pigeons should extend \emph{all}
the injective assignments on an earlier set. For this to happen the
new pigeons must find enough holes outside the entire neighborhood of
the earlier set.

For a positive integer \(m\) the parameters are
\[
     u=480m,\qquad k=u-1,\qquad R_*=148m,\qquad z=36m,\qquad d=18m .
\]
We write \([v]=\{1,\ldots,v\}\). The pigeons form \(P=\{0\}\cup[k]\)
and the holes form \(Q=[k]\), with distinct vertices for the two
copies of each nonzero index. In a bipartite graph between them,
\(\Gamma(C)\) denotes the neighborhood of \(C\subseteq P\), and
\(\Gamma(i)=\Gamma(\{i\})\). The \emph{surplus} of \(C\) is
\(\sigma(C)=|\Gamma(C)|-|C|\).

\begin{lemma}\label{lem:graph}
There is a graph of maximum degree at most three on each side in which
pigeon \(0\) has degree at most two and every \(i\in[k]\) has a
\emph{home edge} to hole \(i\). Every proper \(C\subsetneq P\)
has nonnegative surplus, and
\[
            \sigma(C)\ge z\qquad(R_*\le |C|\le 2R_*).
\]
\end{lemma}

\begin{proof}
Three independent uniform bijections from \(P\) to \(Q\) augmented
by one additional hole define the edges. Deletion of the additional
hole and identification of repeated edges give a simple graph.
The first bijection labels the pigeons by their images, with label
\(0\) for the preimage of the deleted hole. This gives all the
degree and home-edge properties. The neighborhood inequalities
quantify over all sets and can be tested before relabeling.

If a set of \(a\) pigeons has negative surplus, the three images of
the set before deletion lie in a common \(a\)-set of augmented holes.
For a fixed pair of \(a\)-sets this has probability
\(\binom ua^{-3}\). Summing over the two sets and then over the
nontrivial sizes gives a failure probability at most
\[
       \sum_{a=1}^{u-1}\binom ua^{-1}
       \le \frac{2}{u}+\frac{u-3}{\binom u2}
       <\frac4u\le\frac1{120}.
\]

Failure of the stronger inequality at size \(a\) puts the three
images in some \((a+z)\)-set of augmented holes. For a fixed pair
of sets the probability is \(\bigl(\binom{a+z}a/\binom ua\bigr)^3\).
The union bound at this size is therefore
\begin{equation}\label{eq:failure}
 F(a)=\frac{\binom u{a+z}\binom{a+z}a^3}{\binom ua^2}
     =\frac{(a+z)!^2(u-a)!^2}{u!\,(u-a-z)!\,a!\,z!^3}.
\end{equation}
The factorial expression is invariant under \(a\mapsto u-z-a\).
Since \(u-z=3R_*\), the two endpoints of our interval have equal
values. Moreover
\[
    \frac{F(a+1)}{F(a)}
       =\frac{(a+1+z)^2}{a+1}\,\frac{u-a-z}{(u-a)^2}
\]
increases with \(a\) throughout the interval. Indeed,
\((v+z)^2/v\) increases for \(v>z\), whereas \((v-z)/v^2\)
decreases for \(v>2z\), and \(u-2R_*>2z\). Thus \(F\) attains
its maximum at an endpoint.

The elementary factorial estimate in Appendix~\ref{app:factorials}
gives \(F(R_*)<\frac3{16}\frac1{16m}(9/16)^m\). There are
\(148m+1\) sizes in the interval, so the probability that either
neighborhood condition fails is less than
\[
 \frac1{120}+(148m+1)\frac3{16}\frac1{16m}
                   \left(\frac9{16}\right)^m
 \le \frac1{120}+\frac{149\cdot3\cdot9}{4096}<1 .
\]
This proves existence for every \(m\ge 1\).
\end{proof}

In the rest of the proof the graph is fixed. All its sets of at
most \(2R_*<u\) pigeons admit injections into neighboring holes, by
Lemma~\ref{lem:hall} applied to their subsets. For each \(T\subseteq P\)
of size at most \(d\), let \(C(T)\) minimize the surplus among
supersets of \(T\) of size at most \(2R_*\). Among minimizers we
choose one of smallest cardinality, resolving any remaining ties
once and for all.

\begin{lemma}[Fixed extension]\label{lem:fresh}
For \(C=C(T)\) we have \(|C|<R_*\). Whenever \(C\subseteq D\subseteq P\)
and \(|D|\le 2R_*\), there is an injection of \(D\setminus C\) into
neighboring holes outside \(\Gamma(C)\). It extends every injection
on \(C\) to an injection on \(D\).
\end{lemma}

\begin{proof}
The degree bound gives \(\sigma(T)\le 2|T|\le z\). A minimum below
\(z\) cannot occur in the interval from \(R_*\) to \(2R_*\).
If the minimum equals \(z\), then \(T\) is itself a minimizer, and
the cardinality rule gives \(|C|\le |T|\le d<R_*\).
For every \(U\subseteq D\setminus C\), minimality gives
\[
      0\le\sigma(C\cup U)-\sigma(C)
        =|\Gamma(U)\setminus\Gamma(C)|-|U| .
\]
Hall's criterion in the graph with \(\Gamma(C)\) removed gives the
claimed injection. Its image is disjoint from every possible image of
\(C\).
\end{proof}

Mik\v{s}a and Nordstr\"om~\cite[Lemma~4.30]{MN} study stability
of ordered reductions under enlargement of support in polynomial
calculus. Here the surplus minimizer for a support of size at most
\(18m\) has size below \(148m\), so two minimizers have union of
size below \(296m\). For either minimizer, one assignment outside
its entire neighborhood extends all injections to the union.
Substituting it eliminates each monomial using a new coordinate
or strictly reduces its support.

\section{Normal forms for local functions}\label{sec:normal}

An assignment \(x\) belongs to \(X=\prod_{i\in P}\Gamma(i)\), with
\(x_i\) the hole chosen by pigeon \(i\). There are no injective
assignments in \(X\). For \(D\subseteq P\) we write \(\Inj(D)\)
for the injective elements of the smaller product
\(\prod_{i\in D}\Gamma(i)\). A function of the coordinates in \(D\)
can be viewed either on that product or on \(X\). Its restriction to
\(\Inj(D)\) refers to the former interpretation.

\begin{proposition}\label{prop:weights}
Over every field \(\F\) there are weights \(w:X\to\F\) satisfying
\begin{equation}\label{eq:weights}
       \sum_{x\in X}w(x)=1,\qquad
       \sum_{x\in X}w(x)g(x)=0
\end{equation}
for every function \(g\) of a set \(S\) of at most \(d\) coordinates
that vanishes on \(\Inj(S)\).
\end{proposition}

The second identity says that the marginal on each such \(S\) is
supported on injections. Indeed, the indicator of any noninjective
pattern is an admissible \(g\), and these indicators span the functions
vanishing on \(\Inj(S)\). The point is to realize all the marginals
by one linear functional.

\begin{proof}
For each \(i\) a fixed default hole in \(\Gamma(i)\) singles out a
basis of the functions on that coordinate. The basis consists of the
constant \(1\) and the singleton indicators of all choices other than
the default. Evaluation at the default determines the constant
coefficient, and subtraction determines each remaining coefficient.
Products of these functions form a basis of \(\F^X\). We call a
product a monomial and call the set of coordinates at which it has an
indicator its support. The order on monomials is by increasing support
size, with ties resolved by one fixed total order on the entire basis.
In particular, every smaller coordinate product inherits the same order.

For \(|D|\le 2R_*\) the monomials supported in \(D\) restrict to a
spanning family on \(\Inj(D)\), since every function there extends to
the product on \(D\). Such a monomial belongs to \(\mathcal B_D\)
precisely when its restriction lies outside the span of the restrictions
of all earlier monomials supported in \(D\). These selected restrictions
form a basis. The first monomial, \(1\), belongs to \(\mathcal B_D\)
because \(\Inj(D)\) is nonempty.

For a function \(g\) of \(D\), its normal form \(N_D(g)\) is the
unique linear combination of the monomials in \(\mathcal B_D\)
agreeing with \(g\) on \(\Inj(D)\). The result is the combination
itself as a function on \(X\), so normal forms on different sets can
be compared as vectors. Uniqueness makes \(N_D\) linear.

We claim that whenever \(C=C(T)\subseteq D\) and \(|D|\le 2R_*\),
\begin{equation}\label{eq:compatibility}
        N_D(g)=N_C(g)\qquad\text{for every function \(g\) of \(C\)} .
\end{equation}
In fact \(\mathcal B_C\subseteq\mathcal B_D\). If a monomial in
\(\mathcal B_C\) failed to belong to \(\mathcal B_D\), it would agree
on \(\Inj(D)\) with a combination of earlier monomials. The fixed
assignment to \(D\setminus C\) from Lemma~\ref{lem:fresh} makes this
an identity on \(\Inj(C)\). The left side stays unchanged. On the
right a monomial supported in \(C\) stays earlier in the common order.
Every other monomial becomes zero or loses at least one coordinate
of its support, so any surviving term is again earlier. This contradicts
membership in \(\mathcal B_C\). Now \(N_C(g)\) already agrees with
\(g\) on \(\Inj(D)\), since restriction of an injection to \(C\)
is injective. Uniqueness in the larger basis proves
\eqref{eq:compatibility}.

The global operator \(\NN:\F^X\to\F^X\) is defined by linearity from
its values on monomials \(M_T\) with support \(T\),
\[
     \NN(M_T)=
       \begin{cases}
         N_{C(T)}(M_T), & |T|\le d,\\
         0,             & |T|>d .
       \end{cases}
\]
For \(T\subseteq S\) with \(|S|\le d\), the union
\(D=C(T)\cup C(S)\) has size less than \(2R_*\). Applying
\eqref{eq:compatibility} to each of the two minimizing sets gives
\[
     \NN(M_T)=N_{C(T)}(M_T)=N_D(M_T)=N_{C(S)}(M_T).
\]
Thus \(\NN\) agrees with \(N_{C(S)}\) on \emph{every} function of
\(S\). In particular \(\NN(1)=1\). If \(g\) in the proposition
vanishes on \(\Inj(S)\), it also vanishes on \(\Inj(C(S))\), so
\(\NN(g)=0\).

For any \(x^*\in X\) we now have a linear functional
\(g\mapsto(\NN g)(x^*)\). Its coefficients in point evaluations are
\[
         w(x)=\bigl(\NN\ind_{\{x\}}\bigr)(x^*) .
\]
Expanding \(g\) in point indicators gives \eqref{eq:weights}.
\end{proof}

No division enters the definition of the weights. In particular there
is no normalization by the number of injections and no assumption on
the characteristic. Linear independence in the definition of
\(\mathcal B_D\) is tested over the field in question.

\subsection{Why local extensions matter}

A small example illustrates why the choice of graph matters even
without a positivity requirement. Suppose four pigeons can each visit all
three holes. Write \(m_i(a)\) for the weight of \(x_i=a\) and
\(m_{ij}(a,b)\) for the weight of \(x_i=a,x_j=b\). If every triple
marginal were supported on injections, then for any two distinct
holes \(a,b\) and three distinct pigeons \(i,j,l\) we would have
\[
         m_{ij}(a,b)+m_{il}(a,b)=m_i(a).
\]
Exactly one of \(j,l\) occupies \(b\) on such an injective triple.
Comparing the three possible pairs of other pigeons shows that
\(m_{ij}(a,b)\) is independent of \(j\). Its double equals \(m_i(a)\).
The two values for \(b\ne a\) also sum to \(m_i(a)\), so they are
equal by subtraction. Interchanging the two specified pigeons shows
that these pair weights have a common value \(\lambda\). Indeed any
two pigeon-hole pairs have a third pair differing from both in both
coordinates. Every singleton weight is then \(2\lambda\) and the
total mass is \(6\lambda\). Mass one is impossible in characteristics
two and three. Lemma~\ref{lem:fresh} supplies precisely the additional
extension property used in the normal form argument.

\section{\texorpdfstring{T\kern0.04em wo}{Two} ports and five records}\label{sec:ports}

The graph of Section~\ref{sec:graph} will occupy only part of the
matching instance. The remaining blocks supply many independent
functions of a rectangle. The parameters relating the two sizes are
\[
  N=13u-1,\qquad n'=2(N+1)=12480m,\qquad
  t=9m-1,\qquad h=k-t=471m .
\]
For now each shore has \(n'\) vertices in blocks \(0,1,\ldots,N\)
of two ports each. We call block \(0\) the extra block and the other
\(N\) blocks ordinary. A rectangle \(A\times B\)
selects a single port \(a_0\in\{1,2\}\) of its left block \(0\) for
\(A\) and includes both ports of its right block \(0\) in \(B\).

In each ordinary block a record describes the left ports in \(A\)
and the right ports \emph{outside} \(B\). The alphabet is
\[
          \ZZ=\{\varnothing\}\cup\{(a,b):a,b\in\{1,2\}\}.
\]
The empty record selects no left port and omits no right port. A
record \((a,b)\) selects left port \(a\) and omits right port \(b\).
Each ordinary block thus selects as many left ports as it omits on
the right. Block \(0\) accounts for the entire excess of one in
\(|A|+|B|=n'+1\). The records can be recovered from the rectangle,
so the product
\[
                       \Omega=\{1,2\}\times\ZZ^N
\]
indexes distinct Hall rectangles. These will be the columns of \(M\).

For comparison with Note~000153~\cite{A153}, consider the cut
defined by \(A\cup(R\setminus B)\). Our negative graph omits only
\(A\times B\) and keeps \((L\setminus A)\times(R\setminus B)\).
The cut functional is nonzero on these reverse crossings.
To bound rank under this one-sided Hall mask, we combine the
differences below with the cancellation of
Section~\ref{sec:active}, both valid in every characteristic.

\subsection{Independent differences}

For a vector \(v\in\F^{\ZZ}\) its mass is
\(\mu(v)=\sum_{z\in\ZZ}v(z)\). With \(\delta_z\) the point mass at
\(z\), the vectors
\[
       \eps=\delta_\varnothing,\qquad
       \DD=\{\delta_{(a,b)}-\eps:a,b\in\{1,2\}\}
\]
give the decomposition
\[
       \F^{\ZZ}=\langle\eps\rangle\oplus W,\qquad
       W=\ker\mu=\operatorname{span}\DD .
\]
Indeed \(\mu(\eps)=1\), and the four differences form the identity
matrix on the four nonempty records. In characteristic two the two
nonzero coefficients of each difference are both one and still sum
to zero. In characteristic five the constant vector on \(\ZZ\)
has mass zero, whereas \(\eps\) still has mass one.

For the difference indexed by \((a,b)\), the internal bijection
sending \(a\) to \(b\) misses the rectangle on the entire support
of the difference. On the empty record there is no selected left
port, and on the other record its mate is omitted. A block carrying
this vector and this bijection will be called \emph{inactive}.

The empty record is essential to this particular basis. Among the
four nonempty records alone, two distinct records admit a common
avoiding bijection precisely when they differ in both coordinates.
This gives two disjoint pairs. Their differences span only two
dimensions of the three-dimensional space of mass zero. A single
empty record can pair with every other record, giving the full
four-dimensional space of mass zero on \(\ZZ\).

\subsection{What a marginal detects}

On \(v\) ordinary coordinates, the product basis from
\(\{\eps\}\cup\DD\) splits the tensor space according to which
coordinates carry \(\eps\). We call \(\langle\eps\rangle\) the
mass direction. Let \(\LL_s^{(v)}\) denote the direct sum of the
spaces with at most \(s\) mass directions and \(W\) in the remaining
coordinates. The layer dimensions and their sums are
\begin{equation}\label{eq:layers}
       D_j^{(v)}=\binom vj 4^{v-j},\qquad
       A_s^{(v)}=\dim\LL_s^{(v)}=\sum_{j=0}^s D_j^{(v)} .
\end{equation}
Out-of-range layers and empty sums have value zero. We abbreviate
\(D_j^{(N)}\) to \(D_j\).

A marginal retaining a set of coordinates sums over all other
coordinates. On a product vector each summation removes an \(\eps\)
factor or annihilates the vector if the factor belongs to \(W\).
For example, summing the last coordinate of
\(w_1\otimes w_2\otimes\eps\), with \(w_1,w_2\in\DD\), recovers
\(w_1\otimes w_2\), while either of the other two summations gives
zero.

\begin{lemma}\label{lem:marginals}
All marginals retaining at most \(b\) of the \(v\) coordinates vanish
if and only if every nonzero term in the product basis expansion has
at least \(b+1\) factors from \(W\). The assertion remains valid with
additional coordinates always retained.
\end{lemma}

\begin{proof}
A basis term survives a marginal exactly when every coordinate
carrying a difference is retained. The surviving terms restrict to
distinct basis terms because all deleted factors were \(\eps\).
Thus a term with at most \(b\) differences would be detected by the
marginal retaining just their positions. Conversely, every term with
more than \(b\) differences vanishes under each indicated summation.
With additional coordinates the argument applies at each fixed value
of those coordinates.
\end{proof}

\section{How a hit reveals a collision}\label{sec:active}

For any \(k\)-set \(S\subseteq[N]\) the blocks in \(S\) are
\emph{active}. The graph of Lemma~\ref{lem:graph} can be relabeled
with pigeons \(\{0\}\cup S\) and holes \(S\), preserving all home
pairs. A pigeon that chooses its home hole will be represented by
the empty record. Consequently only the other edges need ports.

After the home edges are set aside, every vertex is incident with
at most two edges. At each vertex these incidences receive distinct
ports. The two ports assigned to each non-home edge are paired
across the shores. This partial matching extends by an arbitrary
bijection of the unused ports to a perfect matching \(\sigma_S\)
on the blocks \(\{0\}\cup S\). The added edges will be called
completion edges. Home edges remain available in the assignment
space \(X\).

\subsection{The record of an assignment}

For \(q\in S\), let \(j(q)\) be the pigeon on the non-home edge
entering port \(2\) of hole \(q\), if such an edge exists. Given
\(x\in X\), the selected port \(a_0\) is the port of \((0,x_0)\)
at pigeon \(0\). Block \(q\) has the empty record when \(x_q=q\).
Otherwise its record is \((a_q,b_q)\) where \(a_q\) is the port
of \((q,x_q)\) at pigeon \(q\) and
\[
        b_q=
        \begin{cases}
           2, & \text{if \(j(q)\) exists and \(x_{j(q)}=q\)},\\
           1, & \text{otherwise}.
        \end{cases}
\]
Thus port \(2\) has priority for omission whenever the home pigeon
leaves and an arrival requests that port. This priority rule makes
the whole record at \(q\) a function of at most two choices,
\(x_q\) and \(x_{j(q)}\).

Writing \(\rho_S(x)\) for the resulting tuple of records, we obtain
a vector on the extra and active coordinates by summing the weights
of Proposition~\ref{prop:weights} over its fibers,
\[
        p_S(y)=\sum_{x:\rho_S(x)=y}w(x),\qquad
        \sum_y p_S(y)=1 .
\]
The second identity will give independence. For the edge ranks we
need the effect of multiplying this vector by \(\chi_e\).

\subsection{The destination record}

Every selected left port in these blocks belongs to an assigned
non-home edge, so no completion edge can hit. For the edge \(e\)
representing \((i,q)\), where \(i\ne q\), its left endpoint is
selected exactly when \(x_i=q\). Conditional on that equality, a
hit occurs in precisely the following cases.
\[
\begin{array}{c|l}
 \text{Incoming port at }q & \text{Condition for a hit}\\ \hline
 2 & x_q=q\\
 1 & x_q=q\ \text{or}\ \bigl(j(q)\text{ exists and }x_{j(q)}=q\bigr)
\end{array}
\]
Indeed, if \(q\) stays home then both right ports belong to \(B\).
If \(q\) leaves, an arrival at port \(2\) ensures its own omission.
An arrival at port \(1\) then hits only if another pigeon arrives at
port \(2\) and receives priority.

In the first case a hit exhibits a collision between \(i\) and \(q\).
In the second, \(i\) collides with \(q\) or with the distinct pigeon
\(j(q)\). Thus the hit test reads at most the three pigeons
\(i,q,j(q)\), omitting an absent index. Crucially, the same choices
determine the entire record at the destination \(q\).

\begin{lemma}\label{lem:hit}
For a non-home edge represented by \(e\) with destination \(q\), the
vector \(p_S\chi_e\) has zero marginal on the extra coordinate,
the record at \(q\), and any set of at most \(t-1\) other active
coordinates, all retained together. Every nonzero term therefore has
at least \(t\) factors from \(W\) in \(S\setminus\{q\}\).
\end{lemma}

\begin{proof}
For \(T\subseteq S\setminus\{q\}\) with \(|T|\le t-1\), a particular
entry of the marginal is the weighted sum of the hit indicator
multiplied by the indicator of prescribed records on
\(\{0,q\}\cup T\). Pulled back along \(\rho_S\), this product depends
on at most
\[
                 3+1+2|T|\le 4+2(t-1)=18m=d
\]
pigeons. The first three account for both the hit and the destination,
one more accounts for the extra port, and each member of \(T\)
costs at most two. On injective choices of these pigeons the product
vanishes, so \eqref{eq:weights} makes the entry zero. The conclusion
about factors follows from Lemma~\ref{lem:marginals} with \(0\) and
\(q\) always retained.
\end{proof}

\section{The full rank and the edge ranks}\label{sec:rank}

For every \(k\)-set \(S\subseteq[N]\) and every choice of
\(v_i\in\DD\) for \(i\in[N]\setminus S\), the matrix \(M\)
has the row
\begin{equation}\label{eq:row}
       f_{S,v}=p_S\otimes\bigotimes_{i\in[N]\setminus S}v_i ,
\end{equation}
with factors placed at their indexed positions in \(\Omega\).
The associated perfect matching consists of \(\sigma_S\) and the
internal bijections specified by the differences \(v_i\).

For a fixed \(S\), summation over block \(0\) and the coordinates of
\(S\) recovers \(\bigotimes_{i\notin S}v_i\) from \eqref{eq:row}
because \(p_S\) has mass one. A row for a different \(k\)-set \(S'\)
vanishes under this summation. Indeed some member of \(S\setminus S'\)
carries a difference of mass zero. The surviving products are a basis
of the tensor product of the inactive \(W\) spaces. Applying this
summation for each \(S\) to any relation among the rows proves
\[
                  \rank M=\binom Nk4^{N-k}=D_k .
\]

\subsection{A common space for a fixed edge}

The row set of \(M_e\) can involve many active sets \(S\). Bounding
each of their ranks separately would lose the gain from the choice
of \(S\). The position of the destination gives a common set of
coordinates on which to count all these rows together.

\begin{proposition}\label{prop:edge}
Every edge \(e\) satisfies \(\rank M_e\le 3A_{h-1}^{(N-1)}\).
\end{proposition}

\begin{proof}
Extension by zero embeds the row space of \(M_e\) in \(\F^\Omega\)
without changing its dimension. A row whose matching contains \(e\)
becomes \(f_{S,v}\chi_e\). This is zero if \(e\) is an inactive or
a completion edge. All remaining cases have a common ordinary
destination block \(q\) and a source block \(i\ne q\), determined
by \(e\) alone. In these cases \(\chi_e\) depends only on the active
and extra coordinates, so the product changes just the \(p_S\)
factor of \eqref{eq:row}.

Among the \(N-1\) ordinary positions outside \(q\), every surviving
term has the \(N-k\) inactive differences and at least \(t\) more
differences by Lemma~\ref{lem:hit}. At most
\[
                (N-1)-(N-k+t)=h-1
\]
mass directions remain. Hence every row belongs on those positions
to the same space \(\LL_{h-1}^{(N-1)}\), with coordinates \(0,q\)
as yet unrestricted.

The incoming port of \(e\) must belong to \(B\). Exactly three
destination records allow this, namely the empty record and the two
records omitting the other port. If \(i=0\), the left endpoint of
\(e\) fixes \(a_0\), giving dimension at most \(3A_{h-1}^{(N-1)}\).

For \(i\ne 0\) either extra port is possible, but the source record
must be one of the two nonempty records with the prescribed left
port. To see the effect on the count, let these records be \(z,z'\).
At coordinate \(i\) we may replace \(\eps\) by \(\delta_z\) and
choose the four differences \(\delta_y-\delta_z\), \(y\ne z\),
as a basis of \(W\). Indeed, two vectors of mass one differ by an
element of \(W\). Expansion from either basis to the other cannot
increase the number of mass directions. Thus the spaces defined by
an upper bound on this number are unchanged.

In the new basis, support on \(\{z,z'\}\) leaves just \(\delta_z\)
and \(\delta_{z'}-\delta_z\). Evaluation at each forbidden \(y\)
forces the corresponding difference coefficient to vanish, even with
vector coefficients on the other coordinates. The difference leaves
room for \(h-1\) mass directions elsewhere and the point mass leaves
room for \(h-2\). Including both extra choices and the three
destination records gives dimension at most
\[
       6\bigl(A_{h-1}^{(N-2)}+A_{h-2}^{(N-2)}\bigr)
                       \le 3A_{h-1}^{(N-1)} .
\]
The inequality follows from
\(A_s^{(v+1)}=4A_s^{(v)}+A_{s-1}^{(v)}\) and
\(A_{s-1}^{(v)}\le A_s^{(v)}\). This treats all possible sources.
\end{proof}

The dimensions just counted are exact for the spaces defined by the
marginal and support conditions alone. A particular edge submatrix
may have smaller rank. For example, a hit at port \(2\) of a non-home
edge forces the destination record to be empty.

\subsection{The size of the gap}

For \(1\le j\le k\) the layer dimensions in \eqref{eq:layers} satisfy
\[
       \frac{D_{j-1}}{D_j}=\frac{4j}{N-j+1}<\frac13 ,
\]
since \(13j\le 13(u-1)<N+1\). Removing one specified mass direction
gives \(D_{j-1}^{(N-1)}=(j/N)D_j\). As \(h/N<1/13\), summing the
geometric majorant backwards from layer \(h\) gives
\begin{equation}\label{eq:edge}
    r\coloneqq 3A_{h-1}^{(N-1)}
      =3\sum_{j=1}^{h}\frac jN D_j
      \le \frac3{13}\sum_{j=0}^{h}D_j
      \le \frac9{26}D_h .
\end{equation}
The rank inequality \eqref{eq:transfer}, the independence of the
rows \eqref{eq:row} and Proposition~\ref{prop:edge} now yield
\begin{equation}\label{eq:product}
  s_{\F}(n')\ge \frac{D_k}{r}
      \ge \frac{26}{9}\frac{D_k}{D_h}
      =\frac{26}{9}\prod_{i=1}^{9m-1}\frac{12u+i}{4(u-i)} .
\end{equation}
Here the successive layers run from \(j=k\) down to \(h+1\), so
\(j=u-i\). Every factor exceeds three. The small increase along
the product gives the stated numerical exponent.

\subsection{The exponent and the loss from rounding}

For \(\eta=3/160\) and \(0\le x\le\eta\) let
\[
             \phi(x)=\log_2\frac{12+x}{4(1-x)} .
\]
Since \(u\eta=9m\), the logarithm of the product in
\eqref{eq:product} is the sum of \(\phi(i/u)\) over all right
endpoints of the mesh \(1/u\) on \([0,\eta]\) except the last.
Monotonicity gives
\[
         \log_2(D_k/D_h)\ge u\int_0^\eta\phi(x)\,dx-\phi(\eta).
\]
An antiderivative is
\((12+x)\log_2(12+x)+(1-x)\log_2(1-x)-2x\).
Since \(n'=26u\), the coefficient per vertex on one shore is
\[
 \begin{aligned}
 c_{13}
    &=\frac1{26}\int_0^\eta\phi(x)\,dx\\
    &=\frac1{4160}\log_2
       \left(\frac{1923^{1923}157^{157}}{1920^{1920}160^{160}4^3}\right)
      >\frac1{867}.
 \end{aligned}
\]
The strict bound follows from the two integer comparisons
\[
  6\cdot1923^{1923}157^{157}>167\cdot1920^{1920}160^{160}4^3,
  \qquad 167^{867}>2^{4160}6^{867}.
\]
Also \(2^{-\phi(\eta)}=628/1923\), and squaring shows that
\((26/9)(628/1923)>2^{-1/2}\). We have proved the finite estimate
\[
                    \frac{D_k}{r}\ge 2^{c_{13}n'-1/2}.
\]

For \(n\ge 12480\) let \(m=\lfloor n/12480\rfloor\), so
\(0\le n-n'<12480\). Every matching extends by the same fixed
pairs between the new left and right vertices. Every rectangle
extends by adding all new left vertices to \(A\) and no new right
vertices to \(B\). The new size sum is \(n+1\). No added matching
edge is a hit, and incidences of old edges are unchanged. Thus the
matrix retains its rank and the bound on every edge rank. In
particular
\[
      s_{\F}(n)\ge \frac{D_k}{r}
       \ge 2^{n'/867-1/2}\ge 2^{n/867-15},
\]
where \(12480/867<14.5\). For \(1\le n<12480\) the last lower
bound follows from \(s_{\F}(n)\ge 1\), since the predicate is
nonconstant.

For the upper bound the target is the all-ones vector with one
coordinate for each \(H\in\HH\). For every \(e\in H\) a unit row
in coordinate \(H\) has label \(e\). The available rows span the
target precisely when the graph meets every rectangle, which is
the matching criterion of Lemma~\ref{lem:hall}. There are at most
\(2^n2^n\) rectangles and at most \(n^2\) rows per rectangle.
This completes the proof of \eqref{eq:main}.

\section{Linear secret sharing}\label{sec:sharing}

We give a direct proof of the matching case of Khazaei's
amortized rank bound~\cite[Theorem~3.1]{Kha26}. Replacing \(1\)
in Lemma~\ref{lem:transfer} by \(I_\ell\) charges each share
symbol once, even if it contributes to several secret coordinates.

\subsection{Reconstruction and perfect privacy}

In a perfect linear secret-sharing scheme (LSSS) the secret map
\(T:V\to\F^\ell\) is a surjective linear map. The share map \(G:V\to\F^s\)
consists of linear forms grouped by participant. There are \(s_e\)
forms labeled by edge \(e\), with \(s=\sum_{e\in E}s_e\). The space
\(V\) may, for example, have coordinates for the secret and the
dealer's randomness. We may always work in finite dimension by
replacing \(V\) with the image of the joint map \((T,G)\) and using
coordinate projections. For a coalition \(J\subseteq E\) the map \(G_J\)
consists of its forms. Writing \(\rows(U)\) for the span in \(V^*\)
of the coordinate forms of a map \(U\), the conditions are
\[
\begin{aligned}
 \rows(T)&\subseteq\rows(G_J)
      &&\text{if \(J\) contains a perfect matching},\\
 \rows(T)&\cap\rows(G_J)=\{0\}
      &&\text{otherwise}.
\end{aligned}
\]

Over a finite field, with the dealer uniform on the fiber of \(T\)
for the given secret, these are exactly reconstruction and perfect
privacy. The shares determine the secret if and only if their common
kernel lies in \(\ker T\), which is the row containment above. For
an unauthorized share map \(U=G_J\), the trivial intersection
condition is equivalent to
\[
                         T(\ker U)=\F^\ell .
\]
Indeed, a nonzero linear functional annihilating this image would
give a nonzero combination of secret coordinates vanishing on
\(\ker U\), hence belonging to \(\rows(U)\). Conversely, any nonzero
common form gives such a functional. Surjectivity on \(\ker U\)
allows translation between any two dealer fibers by a vector that
fixes the unauthorized shares. Their distributions are therefore
identical. A nonzero common form would reveal a nonzero linear
function of the secret and violate privacy.

The algebraic conditions make sense over infinite fields as well,
without a uniform distribution on the field. They also capture the
lower bound for any perfectly private sharing with linear reconstruction
on its possible outputs. In that setting \(V\) can be the linear
span of all possible joint secret and share vectors, with \(T,G\)
the coordinate projections. Every secret is possible, and the
reconstruction identities extend linearly to this span. A nonzero
common form would already reveal a nonzero secret combination on
the original outputs. Hence privacy guarantees the second condition
regardless of how the dealer samples the shares.

\subsection{The contribution of one share symbol}

For each matching \(\pi_i\) reconstruction gives an \(\ell\times s\)
matrix \(P_i\) with
\[
           P_iG=T,\qquad (P_i)_{\cdot j}=0\ \text{if }e_j\notin\pi_i,
\]
where \(e_j\) labels share symbol \(j\). For a rectangle \(H\) the
coalition \(E\setminus H\) is unauthorized. The standard basis of
\(\F^\ell\) therefore has lifts in \(\ker G_{E\setminus H}\).
With these lifts as columns of \(B_H:\F^\ell\to V\) we have
\[
      TB_H=I_\ell,\qquad Q_H=GB_H,\qquad
      (Q_H)_{j\cdot}=0\ \text{if }e_j\notin H .
\]
Consequently \(P_iQ_H=I_\ell\) for every pair \(i,H\).
If \(\pi_i=\pi_{i'}\), we can take \(P_i=P_{i'}\).
The identity holds at each index separately. The rows of \(M\)
may differ, and \(M_e\) retains both indices for \(e\in\pi_i\).

Writing \(p_{ij}\) for column \(j\) of \(P_i\) and \(q_{jH}\) for
row \(j\) of \(Q_H\), we obtain the block matrix identity
\[
    M\otimes I_\ell
       =\sum_{j=1}^s \bigl[\,M_{iH}\,p_{ij}q_{jH}\,\bigr]_{i,H}.
\]
For fixed \(j\), multiplication on the left by a block diagonal
matrix with column blocks \(p_{ij}\) and on the right by one with
row blocks \(q_{jH}\) produces the summand from \(M\). The support
conditions allow \(M\) here to be replaced by \(M_{e_j}\) with zero
rows and columns inserted. Thus one share symbol contributes rank
at most \(\rank M_{e_j}\). On the left, permuting rows and columns
gives \(\ell\) disjoint copies of \(M\). It follows that
\[
          \ell\,\rank M\le\sum_{j=1}^s\rank M_{e_j}
                               \le s\max_e\rank M_e .
\]
For the matrix in Section~\ref{sec:rank}, including its extension to
larger shores, this gives \(s\ge\ell D_k/r\). For \(n<12480\), all
shares together reconstruct the secret, so \(s\ge\ell\). In all
cases the total length is at least \(\ell\,2^{n/867-15}\), proving
the remaining part of the theorem. Some participant consequently
receives at least \(\ell\,2^{n/867-15}/n^2\) symbols.

Conversely, the nonzero target and rows of a one-target program are
linear forms on the dual of its ambient space. As secret and share
forms they give a scalar linear scheme. Span membership gives
reconstruction, and nonmembership gives trivial intersection with
the target line. Independent copies of the upper bound construction
give a scheme of total length at most \(\ell n^2 4^n\).
The lower bound concerns field symbols and assumes linear
reconstruction. The argument gives no lower bound for unrestricted
nonlinear reconstruction.

\section{Monotone formulas}\label{sec:formula}

By monotone formula balancing, the depth bound of Raz and
Wigderson~\cite{RW92} already implies exponential formula size.
The rank witness gives the explicit coefficient \(1/867\) of
\(n\) in the exponent of the leaf bound.

\begin{corollary}
Every monotone Boolean formula for bipartite perfect matching on
\(K_{n,n}\) has at least \(2^{n/867-15}\) leaves.
\end{corollary}

\begin{proof}
The standard formula simulation~\cite{KW93} preserves the number of
variable occurrences. After simplification of constants and binary
parenthesization, an input leaf gives a program with row and target
\(1\). An AND gate gives the direct sum of its child programs with
target \((\tau_1,\tau_2)\), requiring both targets to be spanned.

At an OR gate the ambient space is the direct sum modulo the line
spanned by \((\tau_1,-\tau_2)\). The target is the common class of
\((\tau_1,0)\) and \((0,\tau_2)\). The available direct sum must
contain \(((1+c)\tau_1,-c\tau_2)\) for some \(c\in\F\). At least
one of \(1+c\) and \(-c\) is nonzero in every characteristic, so
some child accepts. Either accepting child suffices, as witnessed by
\(c=0\) or \(c=-1\). The row counts add at both gates, and
\eqref{eq:main} gives the claimed leaf bound.
\end{proof}

A gate shared by several parents can occur repeatedly when a circuit
is expanded into a formula. The simulation therefore gives no
corresponding lower bound on the number of gates in a general
monotone circuit.

\section{Finite examples}\label{sec:examples}

The accompanying \texttt{verify.py} computes small examples over
\(\mathbb F_2,\mathbb F_3,\mathbb F_5\) and \(\mathbb Q\). They
illustrate two distinct questions about the proof. The first is
whether local normal forms agree as functions on the entire product.
On two graphs with ten pigeons and nine holes, the computation
compares the coefficients of the normal forms on the required
unions, including nine cases of an enlarged minimizing set in the
second graph. It also reconstructs the weights and tests the
injection marginals. On the complete four-pigeon example the rank
of the collision constraints is \(64\). Appending the mass equation
increases the rank to \(65\) over \(\mathbb F_5\) and \(\mathbb Q\)
and leaves it at \(64\) over \(\mathbb F_2\) and \(\mathbb F_3\).

The second question is how much of the space in
Proposition~\ref{prop:edge} is occupied by the restricted rows.
For this calculation small cyclic graphs suffice. The computation
solves the marginal equations of Lemma~\ref{lem:hit} directly,
then forms every row and every edge restriction. In the following
examples the ranks agree in all four fields.
\[
 \begin{array}{c|r|r|r}
  (N,k,t) & \rank M & \max_e\rank M_e & 3A_{h-1}^{(N-1)}\\ \hline
  (4,3,1) & 16 & 11 & 336\\
  (5,3,1) & 160 & 81 & 1536\\
  (8,7,2) & 32 & 28 & 233280
 \end{array}
\]
These examples test the incidence and summation arguments at sizes
where the dimension estimate need not give a useful lower bound.
The uniform graph and exponent estimates are proved independently
of these computations.

\appendix
\section{The endpoint estimate for the graph}\label{app:factorials}

For completeness we derive the bound on \(F(R_*)\) in
\eqref{eq:failure} with constants valid even for \(m=1\). For
\(j\ge 1\) write
\[
            j!=C_j\sqrt j\,(j/\mathrm e)^j .
\]
The numbers \(C_j\) decrease. Indeed
\[
       \log(C_j/C_{j+1})
         =(j+1/2)\log(1+1/j)-1>0 ,
\]
where \(\log\) is natural and the average of the strictly convex
function \(1/x\) on \([j,j+1]\) exceeds its midpoint value.
Also \(C_j>\sqrt{2\mathrm e}\). Concavity of \(\log x\) on each
unit interval centered at a positive integer gives
\[
  \log(j!)\ge\int_{1/2}^{j+1/2}\log x\,dx
          =(j+1/2)\log(j+1/2)-j+\tfrac12\log 2 .
\]
Subtracting \((j+1/2)\log j-j\) proves the assertion since
\((j+1/2)\log(1+1/(2j))>1/2\) by integrating \(1/x\) from \(j\)
to \(j+1/2\).

In \(F(R_*)\) the numerator factorials have indices
\(184,184,332,332\) in units of \(m\). Pairing them respectively
with denominator indices \(148,36,296,36\) gives four ratios of
\(C_j\)'s at most one. The two remaining denominator indices are
\(480,36\). Their contribution is less than \(1/(2\mathrm e)<3/16\),
where the series for \(\mathrm e\) gives \(\mathrm e>8/3\).
The square roots contribute
\[
      \frac{184\cdot332}
           {m\sqrt{480\cdot296\cdot148\cdot36^3}}<\frac1{16m}.
\]
The sums of factorial indices agree, so the factors of \(\mathrm e\)
and the common scale \(4m\) cancel in the powers. The remaining
factor is \(K^{4m}\), where
\[
       K=\frac{46^{92}83^{166}}{120^{120}74^{74}37^{37}9^{27}},
       \qquad K^2<\frac34 .
\]
Both inequalities follow by squaring and integer multiplication.
Together the three contributions give
\[
           F(R_*)<\frac3{16}\frac1{16m}\left(\frac9{16}\right)^m ,
\]
as required in Lemma~\ref{lem:graph}.

\section{The rate of the dimension quotient}\label{app:rate}

The choice \(N+1=13u\) gives simple integer parameters. There is
a small distinction between the exponent it yields and the best
rate obtainable by varying this density in the dimension count.
For the quotient
\[
    B_m=\frac{\binom Nk4^{N-k}}
                {3\sum_{j=0}^{h-1}\binom{N-1}j4^{N-1-j}}
\]
at our chosen density, the denominator lies between
\(3(h/N)D_h\) and \((9/26)D_h\) by \eqref{eq:edge}. Both replacing
it by \(D_h\) and replacing the sum of logarithms in
\eqref{eq:product} by its integral change the logarithm by a bounded
amount. In the latter comparison the difference of the two endpoint
sums telescopes. Hence \(\log_2 B_m/n'\) tends to \(c_{13}\).

More generally, suppose that \(u/(N+1)\to\alpha\) while \(k=u-1\)
and \(h=\rho u\) with \(\rho=157/160\). For \(0<\rho\alpha<1/5\)
the successive ratios \(D_{j-1}/D_j\) up through \(j=h\) are
bounded above by a constant less than one. The denominator of \(B_m\)
is again within constant factors of \(D_h\). Summing the logarithms
of \(D_j/D_{j-1}\) from \(h+1\) through \(k\) gives the Riemann
integral
\[
  c(\alpha)=\lim_{m\to\infty}\frac{\log_2 B_m}{2(N+1)}
       =\frac12\int_{\rho\alpha}^{\alpha}
                       \log_2\frac{1-x}{4x}\,dx .
\]
At \(\alpha=0\) the rate is zero by the first denominator term,
\(\binom Nk\le(\mathrm e N/k)^k\), and \(B_m\ge D_k/(3hD_h)\)
for sufficiently small density. At \(\rho\alpha\ge 1/5\) the sum
in the denominator reaches a largest layer on \(N-1\) positions
or comes within \(o(N)\) steps of it. The largest layer is at
least \(5^{N-1}/N\) by the binomial theorem, and the logarithmic
step sizes near it are bounded. Since \(D_k\le 5^N\), the upper
limit of the rate there is nonpositive.

For \(L(x)=\log_2((1-x)/(4x))\), differentiation yields
\[
   2c'(\alpha)=L(\alpha)-\rho L(\rho\alpha),\qquad
   2c''(\alpha)=
   \frac{\rho-1}{\alpha(1-\alpha)(1-\rho\alpha)\ln 2}<0 .
\]
The first derivative tends to positive infinity at zero and is
negative at \(1/5\). The unique maximizing density \(\alpha_*\)
therefore satisfies
\[
   \left(\frac{1-\alpha_*}{4\alpha_*}\right)^{160}
      =\left(\frac{160-157\alpha_*}{628\alpha_*}\right)^{157},
   \qquad
   \frac{78668}{10^6}<\alpha_*<\frac{78669}{10^6} .
\]
The two comparisons follow by cross multiplication at the endpoints.
This optimization concerns the stated dimension quotient with the
graph and marginal estimate fixed. The optimal exponent for monotone
span programs computing perfect matching remains undetermined.

\section*{Formalization}

A companion Lean~4.35.0 archive
(\texttt{bipartite-\allowbreak perfect-\allowbreak matching-\allowbreak
monotone-\allowbreak span-\allowbreak programs-\allowbreak lean4.tar.gz})
formalizes the unnumbered main theorem and the nine numbered results
across twenty-five Lean modules rooted at \texttt{Matching.lean}.
Within namespace \texttt{Matching}, the principal exported declarations
are \texttt{mainTheorem} (main theorem), \texttt{hallCover} and
\texttt{hall} (Lemma~\ref{lem:hall}), \texttt{rankTransfer}
(Lemma~\ref{lem:transfer}), \texttt{network} (Lemma~\ref{lem:graph}),
\texttt{fixedExtension} (Lemma~\ref{lem:fresh}), \texttt{weights}
(Proposition~\ref{prop:weights}), \texttt{marginals}
(Lemma~\ref{lem:marginals}), \texttt{hitMarginals} (Lemma~\ref{lem:hit}),
\texttt{edgeRank} (Proposition~\ref{prop:edge}), and
\texttt{formulaLower} (Corollary~9 in Section~\ref{sec:formula}). All formal proofs
depend only on Lean's standard axioms (\texttt{propext},
\texttt{Classical.choice}, \texttt{Quot.sound}) and are accompanied by a
compressed proof export together with independent \texttt{leanchecker}
and \nolinkurl{nanoda_bin} replay records.

Four scope qualifications apply to the formalization relative to the
prose exposition. First, the quantified field~\(K\) in
\texttt{Matching.\allowbreak mainTheorem} and the existential ambient
space in \texttt{Attain} lie in universe \texttt{Type~0} (covering all
standard small fields such as \(\mathbb{Q}\), \(\mathbb{R}\),
\(\mathbb{C}\), and finite fields; \texttt{programLower} accepts an
ambient vector space in an arbitrary universe, while universe-descent
lemmas are not separately exported). Second, the padding step in
\texttt{Matching/\allowbreak Padding.lean} forbids
\((f\times f)(S)\cup(L_{\mathrm{new}}\times R_{\mathrm{old}})\) via a
general rank-transfer predicate rather than extending~\(S\) to a single
larger Hall rectangle, preserving original edge incidences while giving
zero restricted rank on every added edge. Third, three intermediate
proofs follow equivalent alternative constructions: functional
reconciliation for local weights
(\texttt{Matching/\allowbreak Weights.lean}), an intermediate
ordinary-source estimate
\(12 A_{h-1}^{(N-2)}\le 3 A_{h-1}^{(N-1)}\)
(\texttt{Matching/\allowbreak Edge.lean}), and direct supported
factorization for monotone formulas
(\texttt{Matching/\allowbreak Formula.lean}). Fourth, explanatory
remarks, the finite-field distributional equivalence and converse
construction in Section~\ref{sec:sharing}, historical comparisons, and
the asymptotic density optimization in Appendix~\ref{app:rate} lie
outside the formal theorem map; the companion Python script
\texttt{verify.py} is independent of Lean. Unpacking and offline
verification instructions (including checksum checks, inventory
auditing, and fresh kernel replay) are documented in
\texttt{README.md}.

\section*{Acknowledgments and AI Disclosure}

Qian Peng and Peiwei Wu conceived the research program, formulated the theoretical framework and proof strategy, reviewed and revised the manuscript and the Lean 4 formalization scope, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, Lean 4 formalization, verification scripting, and manuscript drafting.

\end{document}